\documentclass[11pt,leqno]{amsart}
\ifdefined\XeTeXversion\else\ifdefined\pdfoutput\pdfoutput=1\fi\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,textwidth=6.25in,textheight=9in,centering,headheight=14pt,headsep=18pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{booktabs,tabularx,array,longtable,multirow}
\usepackage{xcolor,graphicx,tikz}
\usetikzlibrary{arrows.meta,positioning,calc,fit,patterns,decorations.pathreplacing,matrix,backgrounds}
\usepackage{enumitem}
\usepackage{placeins}
\usepackage{caption}
\definecolor{Ink}{HTML}{22364B}
\definecolor{Blue}{HTML}{285D8F}
\definecolor{Teal}{HTML}{007D79}
\definecolor{Rust}{HTML}{A64836}
\definecolor{PaleBlue}{HTML}{EDF3F8}
\definecolor{PaleTeal}{HTML}{EAF5F2}
\definecolor{PaleRust}{HTML}{F9EEE9}
\definecolor{Ochre}{HTML}{A5752E}
\definecolor{PaleOchre}{HTML}{F7F0E4}
\usepackage[pdfusetitle,colorlinks=true,linkcolor=Blue,citecolor=Blue,urlcolor=Blue,bookmarksnumbered=true]{hyperref}
\hypersetup{pdfauthor={Eren Ercan},pdfsubject={Mathematics; eren321@gmail.com}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}

\newtheorem{question}[theorem]{Question}

\theoremstyle{plain}
\newtheorem{maintheorem}{Theorem}

\theoremstyle{remark}
\numberwithin{equation}{section}
\setlist{itemsep=3pt,topsep=5pt}

\tikzset{>=Latex, every node/.style={font=\small}, map/.style={->,thick,Blue}, block/.style={draw=Blue,rounded corners=2pt,fill=PaleBlue,inner sep=5pt,align=center}, note/.style={align=left,font=\footnotesize}, edge/.style={thick,Blue}}
\allowdisplaybreaks[1]

\newcommand{\C}{\mathbb{C}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\M}{\mathcal{M}}
\newcommand{\hP}{\hat\Pi}
\newcommand{\hX}{\hat X}
\newcommand{\hk}{\hat\kappa}
\newcommand{\ve}{\varepsilon}
\newcommand{\dd}{\mathrm{d}}
\newcommand{\br}[2]{\{#1,#2\}}
\newcommand{\sm}[4]{\left(\begin{smallmatrix}#1&#2\\#3&#4\end{smallmatrix}\right)}
\DeclareMathOperator*{\Res}{Res}

\title{Integrability of closed planar chains and coupled four-bar linkages}
\author{Eren Ercan}
\email{eren321@gmail.com}
\date{}
\begin{document}
\begin{abstract}
For all positive masses and lengths a closed planar chain is meromorphically integrable if and only if it has at most four bars. The result holds for a thrown chain, for a chain with a fixed joint and for one with a fixed bar. For five or more bars even a complete noncommuting family is impossible with arbitrary rational potentials and magnetic fields. For two thrown four-bar loops sharing a bar we classify every component. Integrability requires two parallelograms and holds there precisely when the mass ratios at the ends of the three parallel bars agree. For three or more loops sharing a bar we prove nonintegrability whenever all shape cubics are irreducible, and more generally for components admitting a common endpoint choice. In the shortest chain with a fixed bar two singular times approach one another. Using a joint coordinate as time separates them.
\end{abstract}
\maketitle
\tableofcontents
\medskip
\begin{center}\small
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.26\linewidth} X r@{}}
\toprule
Setting & Conclusion & Section \\
\midrule
Closed polygons & Threshold at four bars, including one fixed joint & \ref{sec:chains}\\
Fixed five-bar & Every meromorphic integral depends on energy & \ref{sec:five}\\
Two loops & Only parallelograms with matching mass ratios & \ref{sec:loops}\\
Three or more loops & A common endpoint choice excludes integrability & \ref{sec:more}\\
Parallelogram cells & Integrability in unbounded dimension & \ref{sec:cells}\\
\bottomrule
\end{tabularx}
\end{center}
\section{Results}
A closed planar chain consists of $n\ge3$ massless bars with lengths $l_1,\dots,l_n>0$, joined by pins to a closed polygon. The joints carry point masses. No forces act, so the only energy is the kinetic energy $K$. We consider three motions.
\begin{itemize}\setlength{\itemsep}{1pt}
\item The chain is \emph{thrown}: all $n$ joints move and have positive masses, and the centre of mass is at rest. There are $n-2$ degrees of freedom, among them the rotation of the whole chain.
\item \emph{One bar is fixed}: $n-1$ rods connect two fixed joints, and the $n-2$ joints between them have positive masses. There are $n-3$ degrees of freedom.
\item With one joint fixed there are $n-2$ degrees of freedom, as for a thrown chain.
\end{itemize}
First integrals are taken meromorphic on the complexified phase space $\M$, which is defined in Section \ref{sec:space}. They include all first integrals that are rational functions of the positions and velocities of the joints. A \emph{complete commuting set} of a system with $d$ degrees of freedom consists of $d$ functionally independent first integrals that commute pairwise.

\begin{theorem}\label{thm:chain}
For all lengths and all positive masses, a closed planar chain of $n$ bars has a complete commuting set of meromorphic first integrals if and only if $n\le4$. This holds in all three cases.
\end{theorem}

For $n=4$ the first integrals are $K$ and the angular momentum if the chain is thrown or fixed at one joint, and $K$ if a bar is fixed. A five-bar linkage with a fixed bar has two degrees of freedom. Here every meromorphic first integral, even with the forces in Theorem~\ref{m:cl}, is a global meromorphic function of the Hamiltonian. Indeed an independent integral would give a commuting pair. At each energy different from the value of the potential at a chosen position the velocity conic is smooth and connected. Over the connected open set of such positions the submersion charts give one meromorphic function of energy. For a constant potential at its own energy, use a nonzero null velocity to obtain a section there too.

\begin{theorem}\label{thm:loops}
Let two closed chains of four bars have one bar in common, let the six joints have positive masses, and let the linkage be thrown. It has three degrees of freedom. No component has a complete commuting set of meromorphic first integrals unless both factors are lines of the shape cubics.
\end{theorem}

The exceptional length lists allow parallelograms and kites. On a line of the projective shape cubic the four oriented edges cancel in pairs. Call this a line component. On it each of the two extra joints of a loop is at an end of the common bar or at such an end plus the same variable vector for that loop.
\begin{theorem}\label{thm:lines}
Choose a line component for each loop. Integrability holds precisely when both are parallelograms and the ratios of the masses at the two ends, in the same order, agree on all three parallel bars. In the other cases the exclusion of Theorem~\ref{m:cl} holds.
\end{theorem}

\begin{proposition}\label{prop:box}
Let a thrown linkage be a box of $N_1\times\dots\times N_k$ parallelogram cells, projected to the plane, with equal masses at all joints and $N_a\le2$ for all $a$. On the component of the configuration space on which all cells are parallelograms, it has $N_1+\dots+N_k$ degrees of freedom and a complete commuting set of first integrals.
\end{proposition}

\begin{maintheorem}\label{m:cl}
In all the negative cases of Theorems \ref{thm:chain}, \ref{thm:loops} and \ref{thm:lines} even a meromorphic family with isotropic common levels is impossible, also after adding any rational potential and closed rational magnetic two-form. The same holds with holomorphic data on the entire regular configuration space.
\end{maintheorem}
For a thrown chain forces here are on relative configurations. All statements concern the regular complex systems. They imply statements about restrictions of these integrals to real motions wherever the regular real locus exists. A stretched polygon at equality in a polygon inequality may have no real flex at all.
\paragraph{Topology.} A real analytic metric on a closed surface of genus at least two has no analytic first integral independent of the energy \cite{Koz}. The configuration surface of the equal-sided five-bar linkage has genus four \cite[Proposition 9]{KP}. For four unit rods between joints at distance $2.2$ the surface is a sphere. Indeed the squared end distance on the three-torus of relative angles has a unique nondegenerate maximum at alignment by the cosine expansion. Its positive critical distances are $2,4$, since every rod at a critical point must be parallel to the resultant. Thus the regular levels between them are spheres. Kozlov and Polekhin \cite{KP} use the first Betti number of the configuration space for chains of rods with equal lengths, between two fixed points or free with an odd number of bars. Their first integrals are analytic on the real phase space, and forces are allowed. Theorem \ref{thm:chain} depends on no property of the lengths. In the opposite direction, Kourganoff \cite{Kou} constructed linkages with Anosov flows.

\section{The configuration space}\label{sec:space}

\paragraph{Null coordinates.} For a joint $v$ at the point $(X_v,Y_v)$ put
\[
p_v^+=X_v+iY_v,\qquad p_v^-=X_v-iY_v .
\]
In the complexified plane $p_v^+$ and $p_v^-$ are independent. A bar of length $l$ between $u$ and $v$ and the kinetic energy of masses $m_v$ are
\begin{equation}\label{eq:bar}
(p_u^+-p_v^+)(p_u^--p_v^-)=l^2,\qquad 2K=\sum_vm_v\,\dot p_v^+\dot p_v^- .
\end{equation}
The rotations $p^\pm\mapsto\lambda^{\pm1}p^\pm$, $\lambda\in\C\setminus0$, are symmetries. For a closed chain with joints $1,\dots,n$ let $x_i=p_{i+1}^+-p_i^+$. Then $p_{i+1}^--p_i^-=l_i^2/x_i$, and modulo translations the configuration space is
\begin{equation}\label{eq:conf}
\Bigl\{x\in(\C\setminus0)^n:\ \sum_{i=1}^nx_i=0,\ \sum_{i=1}^n\frac{l_i^2}{x_i}=0\Bigr\}.
\end{equation}
If the bar $n$ is fixed, $x_n$ is a constant. This is the same as division by the rotations.

\paragraph{Projective closure.} Modulo rotations \eqref{eq:conf} is an open part of the projective variety
\[
\Bigl\{\sum_{i=1}^nx_i=0,\ \ \sum_{i=1}^nl_i^2\prod_{j\ne i}x_j=0\Bigr\}\subset\PP^{n-1},
\]
a hypersurface of degree $n-1$ in $\PP^{n-2}$. By the adjunction formula its dualizing sheaf is trivial. The hypersurface of dimension $n-3$ may be singular. This is noted in \cite{CD}. For $n=4$ it is a plane cubic, generically the elliptic curve that Darboux attached to a four-bar linkage. For $n=5$ it is a quartic surface, the Hessian of the cubic surface
\[
\sum_{i=1}^5x_i=0,\qquad\sum_{i=1}^5\frac{x_i^3}{l_i^2}=0
\]
in Sylvester's form \cite{DG}. For $n=6$ and equal lengths it is the Barth--Nieto quintic $\sum x_i=\sum1/x_i=0$ \cite{GH}. By Theorem \ref{thm:chain} the chain is integrable if and only if this variety has dimension $0$ or $1$.

\begin{lemma}\label{lem:irr}
For $n\ge5$ the variety \eqref{eq:conf} is irreducible for all lengths. For $n=4$ it is irreducible unless the bars form two pairs of equal lengths.
\end{lemma}
\begin{proof}
Let $n\ge5$. Fix $x_4,\dots,x_n$ and put $s=-\sum_{i\ge4}x_i$, $t=-\sum_{i\ge4}l_i^2/x_i$. The fibre
\[
x_1+x_2+x_3=s,\qquad\frac{l_1^2}{x_1}+\frac{l_2^2}{x_2}+\frac{l_3^2}{x_3}=t
\]
has dimension $1$ for all $s,t$. For generic values of $st$ it is an open part of a smooth plane cubic (a torus singularity would require $x_i$ proportional to signed $l_i$, and at the boundary with two coordinates zero the linear terms have nonzero coefficients, also at an intersection of a coordinate line with the line at infinity for $st\ne0$), and $st$ is not constant because $n-3\ge2$. Every component of \eqref{eq:conf} has at least the dimension $n-2$, so it is mapped onto a dense subset of the space of all $(x_4,\dots,x_n)$. Since the generic fibre is irreducible, there is only one component.

Let $n=4$. If the plane cubic is reducible, it contains a line. No coordinate line in the plane is contained in the cubic, by the term omitting that coordinate. On this line the $x_i$ are linear forms, and $\sum l_i^2/x_i=0$ requires that the poles cancel in pairs. So $l_i^2/x_i+l_j^2/x_j=0=l_k^2/x_k+l_m^2/x_m$ on the line, and $\sum x_i=0$ gives $l_i=l_j$ and $l_k=l_m$.
\end{proof}

\paragraph{Phase space.} $\M$ is the part of the tangent bundle of the configuration space on which the configuration space is smooth and $K$ is non-degenerate. It is a complex manifold with the symplectic form of $K$, and it contains the real motions with regular configurations. If the configuration space is irreducible, $\M$ is connected. A differential identity among global meromorphic functions valid on one open set then holds throughout. It is therefore enough to study motions near one place of $\M$, and we choose a place at infinity.

In the proofs we keep the motion of the centre of mass of a thrown linkage. If the linkage with its centre of mass at rest had a complete commuting set, these first integrals and the two components of the total momentum would form one for all motions.

\section{Return maps close to the identity}\label{sec:maps}

Let $c$ be a closed curve in the plane of complex time, and continue the motion with initial state $x$ along $c$. The state at the end is a holomorphic function of $x$, the \emph{return map} of $c$. It is symplectic and preserves every meromorphic first integral, because a first integral is constant along the continued motion. For two maps put $[P,Q]=PQP^{-1}Q^{-1}$ and
\begin{equation}\label{eq:C}
C_{j+1}=[C_j,C_{j-1}]\qquad(j\ge1).
\end{equation}
Let $\Omega\subset\C^\nu$ be a ball with centre $0$, or for $\nu=1$ a sector $\{0<|\ve|<\varrho,\ |\arg\ve|<\vartheta\}$, and $\Omega_+=\Omega\cap(0,\infty)^\nu$.

\begin{proposition}\label{prop:maps}
Let $D$ be a polydisc and let $\iota_\ve:D\to\M$ be holomorphic coordinates for $\ve\in\Omega_+$. Let $C_0(x,\ve)$, $C_1(x,\ve)$ be holomorphic on $D\times\Omega$ and converge to $x$ uniformly on $D$ for $\ve\to0$. For $\ve\in\Omega_+$ let them be return maps in the coordinates $\iota_\ve$. If there is a complete commuting set of meromorphic first integrals, then for some $j$ the map $C_j$ is the identity for all $\ve$.
\end{proposition}
\begin{proof}
\emph{The $C_j$ tend to the identity.} Let $D_\varrho$ be the polydisc of radius $\varrho$ with the centre of $D$, and $\|\cdot\|_\varrho$ the supremum on $D_\varrho$. Cauchy's estimates give
\[
\|[P,Q]-1\|_{\varrho-\vartheta}\le\frac{\mathrm{const}}\vartheta\,\|P-1\|_\varrho\,\|Q-1\|_\varrho
\]
if $\|P-1\|_\varrho$ and $\|Q-1\|_\varrho$ are small compared with $\vartheta$. Take $\vartheta$ proportional to $2^{-j}$ in the step from $C_j$ to $C_{j+1}$. The sizes $e_j$ of $C_j-1$ satisfy $e_{j+1}\le\mathrm{const}\cdot2^je_je_{j-1}$. After $\varrho$ is decreased for $\Omega$, all $C_j$ are defined and holomorphic on $D'\times\Omega$, where $D'$ has half the radius of $D$, and $C_j\to1$ uniformly on $D'$ for every fixed $\ve$.

\emph{In an integrable system they become trivial.} Fix $\ve\in\Omega_+$ and a point of $D'$ at which the first integrals $F_1,\dots,F_d$ of the complete set are holomorphic and have independent differentials. Near it there are canonical coordinates $(F_1,\dots,F_d,G_1,\dots,G_d)$. Let $P$ be a symplectic map close to the identity that preserves the $F_i$. The functions $G_i\circ P-G_i$ commute with all $F_j$, so they depend on $F$ alone, and $P(F,G)=(F,G+a(F))$. Two maps of this form commute. For large $j$ both $C_j$ and $C_{j+1}$ are of this form near the chosen point. So $C_{j+2}=1$ there, and hence on $D'$.

\emph{One $j$ for all $\ve$.} The set $\Omega_+$ is the union of the countably many relatively closed sets $\{\ve:C_j=1\}$. By Baire's theorem one of them has an interior point, and since $C_j$ is holomorphic in $\ve$, it is the identity for all $\ve$.
\end{proof}

\paragraph{Isotropic levels.}
Throughout, a complete family means finitely many first integrals with isotropic common levels at regular points. This includes a commuting family of half the phase dimension. The commutation argument works for this definition as well. Close the family under Poisson brackets and choose a maximal independent subfamily near a generic point. The brackets of its members are locally functions of them. They define a regular Poisson structure on the local target, after shrinking. If the phase dimension is $2d$ and the level dimension is $e$, its rank is $2d-2e$, since the symplectic orthogonal of the level tangent contains that tangent. Local Poisson coordinates give $e$ independent Casimirs on this target. Their lifted Hamiltonian fields span the tangent of each level and commute. Any symplectic map preserving the family preserves those fields, hence acts locally by translation on each level. Two such maps sufficiently close to the identity commute. This argument uses only local coordinates at a regular point, even for integrals with poles elsewhere.

\paragraph{Potentials and magnetic forces.}
We will use the following consequence. A rational potential and a closed rational two-form on configuration space may be added to a geodesic problem with the small return maps above whenever the paths of the limiting construction are meromorphic in the small scale, with finite pole orders along the chosen contours. The two-form is added by pullback to the canonical symplectic form. Omitting its polar set and that of the potential, measuring time in a unit $\zeta$ and multiplying the Lagrangian by $\zeta^2$ gives the original kinetic term with potential $\zeta^2 V$ and magnetic form $\zeta B$. This follows directly by substituting in the equations of motion. The changes are equivalent for each $\zeta\ne0$ by velocity dilation and a constant scaling of the symplectic form.

More precisely, choose generic scaled initial states. Each polar denominator has a first nonzero Laurent coefficient on the limiting solution, since the chart for nonzero scale is open. Zeros in time are isolated and the contours may be perturbed to avoid them. The coefficients stay nonzero on the contours for all states in a smaller fixed polydisc. Spatial derivatives and inversions of kinetic matrices cost only finite further powers. Thus choosing $\zeta=\sigma^N b$ for a sufficiently large integer $N$ gives holomorphic equations on the contours, including at zero, with the old return maps at $b=0$. For two scales used successively one may substitute a sufficiently high power of the inner scale times a new parameter for the outer scale, and then clear both powers. Equivalently fix a generic ray of scales on which none of the countably many nonzero commutator germs vanishes identically (for two independent small variables take generic linear rays after clearing denominators). Compactness of the paths and analytic dependence give the same common domain for the small maps. If the perturbed problem admitted a complete family, Baire's theorem applied on the real open parameter set, followed by analytic continuation to $b=0$, would give an identity for the unperturbed problem. In this argument additional independent geodesic factors may start sufficiently slowly to return identically on all paths. The new forces may couple the factors. The same argument applies to holomorphic forces on the whole regular configuration space without a growth condition: first fix the scales at a point where the maps are small and every commutator is nontrivial. Then take $\zeta$ small on the fixed compact family of paths.

\paragraph{First terms.} If for all functions $f$
\[
f\circ P=f+\sigma^a\br fh+O(\sigma^{a+1}),\qquad f\circ Q=f+\sigma^b\br f{h_*}+O(\sigma^{b+1}),
\]
then
\begin{equation}\label{eq:first}
f\circ[P,Q]=f+\sigma^{a+b}\br f{\br h{h_*}}+O(\sigma^{a+b+1}).
\end{equation}
For a return map the first term is found as follows. Let the Lagrangian be $L_0+\sigma^aL_1+O(\sigma^{a+1})$, and let the motions of $L_0$ be single-valued near the closed curve $c$. Then the return map of $c$ has the first term $\sigma^a\br\cdot h$ with
\begin{equation}\label{eq:h}
h=-\oint_cL_1\,\dd s ,
\end{equation}
where the integral is taken along the motion of $L_0$. To show that no $C_j$ is the identity we compute $c_{j+1}=\br{c_j}{c_{j-1}}$ from the first terms $c_0,c_1$ of $C_0,C_1$. Two lemmas contain all cases that occur. The first belongs to a rod that turns freely with the angle $\theta$, the angular velocity $w$ and the moment of inertia $I$.

\begin{lemma}\label{lem:rod}
Let $\br\theta w=1/I$ with a constant $I\ne0$, and
\[
c_0=\rho_0\,w^2e^{i\mu_0(\theta+ws_0)},\qquad c_1=\rho_1\,w^2e^{i\mu_1(\theta+ws_1)},\qquad \mu_0,\mu_1\in\{1,-1\},
\]
with constants $\rho_0,\rho_1\ne0$. Then no $c_j$ is a constant, for generic $T=s_1-s_0$.
\end{lemma}
\begin{proof}
In the coordinates $\Theta=\theta+ws_0$ and $w$ consider functions $\rho E$ with $E=e^{i(\mu\Theta+\nu wT)}$ and a polynomial $\rho$ in $w,T$. Then
\[
\br{\rho E}{\rho_*E_*}=\tfrac1I\bigl(T(\nu\mu_*-\mu\nu_*)\,\rho\rho_*+i\mu\,\rho\,\partial_w\rho_*-i\mu_*\rho_*\partial_w\rho\bigr)\,EE_* .
\]
The pairs $(\mu,\nu)$ of $c_0$ and $c_1$ are $(\mu_0,0)$ and $(\mu_1,\mu_1)$, and pairs add in every bracket. So the determinant of two consecutive pairs only changes its sign from step to step, and it is always $\pm\mu_0\mu_1=\pm1$. Hence the coefficient of the highest power of $T$ in $c_{j+1}$ is $\pm1/I$ times the product of those of $c_j$ and $c_{j-1}$, and it is not zero. Since $(\mu_j,\nu_j)\ne(0,0)$, no $c_j$ is a constant.
\end{proof}

In the second lemma nothing turns freely. Let $F_0,F_1,F_2,\dots=0,1,1,2,\dots$ be the Fibonacci numbers.

\begin{lemma}\label{lem:fib}
Let $f_0,f_1,y$ be functions with $\br{f_i}y=\nu\omega_if_i$ for constants $\nu\ne0$ and $\omega_i$. Let $y$ vanish on a hypersurface on which $\dd y\ne0$, and let $f_0,f_1$ be holomorphic and different from $0$ at its generic points. Then for $c_0=f_0y^{-\rho_0}$, $c_1=f_1y^{-\rho_1}$ no $c_j$ is a constant in the cases
\[
\text{\textup{(a)}}\ \ (\rho_0,\omega_0)=(3,0),\ (\rho_1,\omega_1)=(0,1);\qquad
\text{\textup{(b)}}\ \ (\rho_0,\omega_0)=(2,3),\ (\rho_1,\omega_1)=(2,-3).
\]
\end{lemma}
\begin{proof}
If $\br fy=\nu\omega f$ and $\br{f_*}y=\nu\omega_*f_*$, then
\[
\br{f\,y^{-\rho}}{f_*\,y^{-\rho_*}}=\nu\,(\rho\,\omega_*-\rho_*\omega)\,ff_*\,y^{-\rho-\rho_*-1}+O(y^{-\rho-\rho_*}).
\]
So up to a constant factor $c_j=g_j\,y^{-\rho_j}+O(y^{-\rho_j+1})$ with a product $g_j$ of powers of $f_0,f_1$ and
\[
\rho_{j+1}=\rho_j+\rho_{j-1}+1,\qquad\omega_{j+1}=\omega_j+\omega_{j-1},
\]
and the step to $c_{j+1}$ brings the factor $-\nu E_j$ with $E_j=\rho_{j-1}\omega_j-\rho_j\omega_{j-1}$. The numbers $\rho_j+1$ satisfy the recursion of the $\omega_j$. Therefore $(\rho_{j-1}+1)\omega_j-(\rho_j+1)\omega_{j-1}$ changes its sign in every step, and with $\omega_j-\omega_{j-1}=\omega_{j-2}$
\[
E_j=(-1)^{j-1}\bigl((\rho_0+1)\omega_1-(\rho_1+1)\omega_0\bigr)-\omega_{j-2}\qquad(j\ge2).
\]
In case (a) $\omega_j=F_j$, $E_1=3$ and $E_j=(-1)^{j-1}4-F_{j-2}$ for $j\ge2$. In case (b) $\omega_0,\omega_1,\omega_2=3,-3,0$ and $\omega_j=-3F_{j-2}$ for $j\ge2$, so
\[
E_1,E_2,E_3=-12,\,15,\,-15,\qquad E_j=3\bigl((-1)^j6+F_{j-4}\bigr)\quad(j\ge4).
\]
Neither $4$ nor $6$ is a Fibonacci number, so $E_j$ is never $0$. Every $c_j$ with $\rho_j>0$ has a pole along $\{y=0\}$. The only other case is $c_1$ in (a), which is not constant because $\omega_1\ne0$.
\end{proof}

\section{Parts that fly apart}\label{sec:apart}

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{closed-apart.pdf}
\caption{A closed chain near infinity. In the complexified plane every joint has two independent positions $p^+$ and $p^-$. The orange bars have length $1/\sigma$ in $p^+$ and length $\sigma$ in $p^-$, the blue bars conversely. The three parts $T_1,T_2,T_3$ are infinitely far apart in both coordinates, and the bar $T_1$ turns freely. The joint $v$ follows $T_1$ in $p^+$ and $T_2$ in $p^-$, the joint $u$ follows $T_3$ in $p^+$ and $T_1$ in $p^-$.}
\label{fig:apart}
\end{figure}

\paragraph{Joints with two bars.} Let the joint $v$ have two bars, of length $l$ to a joint $t$ and of length $l'$ to a joint $t'$. If $p_{t'}^+-p_t^+$ and $p_{t'}^--p_t^-$ are both large, one of the two possible positions of $v$ is
\begin{equation}\label{eq:dyad}
\begin{aligned}
p_v^+&=p_t^++x_v,&\quad x_v&=\frac{l^2}{p_v^--p_t^-},\\
p_v^-&=p_{t'}^-+y_v,&\quad y_v&=\frac{l'^2}{p_v^+-p_{t'}^+},
\end{aligned}
\end{equation}
with small $x_v,y_v$, which are holomorphic functions of the positions of $t$ and $t'$. We write $t\to v\to t'$: the joint $v$ follows $t$ in $p^+$ and $t'$ in $p^-$. So two parts of a linkage that are joined only through such joints can be infinitely far apart, although all bars have finite lengths. Figure \ref{fig:apart} shows this.

\paragraph{The kinetic energy.} Choose \emph{connecting joints} $v$ of the chain, no two of them adjacent. The rest of the chain consists of open chains $T_1,\dots,T_r$, some of which may be single joints. If a bar is fixed, it is one more part $T_0$. Give every connecting joint between $T_i$ and $T_j$ one of its two orientations, for instance $i\to v\to j$. Let $M_i$ be the mass and $P_i^\pm$ the centre of mass of $T_i$ for $i\ge1$, and $P_0^\pm=0$. For $t\in T_i$ put $p_t^\pm=P_i^\pm+\rho_t^\pm$, and
\[
2K_i=\sum_{t\in T_i}m_t\,\dot\rho_t^+\dot\rho_t^-,\quad K_0=0 .
\]
This is the kinetic energy of the thrown chain $T_i$. For $i\to v\to j$ with the neighbours $t\in T_i$, $t'\in T_j$ put $a_v=\rho_t^++x_v$ and $b_v=\rho_{t'}^-+y_v$. Then
\[
2K=\sum_{i\ge1}\bigl(M_i\dot P_i^+\dot P_i^-+2K_i\bigr)+\sum_{i\to v\to j}m_v(\dot P_i^++\dot a_v)(\dot P_j^-+\dot b_v).
\]
Let $D=(D_{ij})$, $i,j\ge1$, be the matrix with $D_{ii}=M_i$ and $D_{ij}=\sum_{i\to v\to j}m_v$ for $i\ne j$.

\begin{lemma}\label{lem:square}
Let $D$ be invertible, $E=D^{-1}$, and $E_{ij}=0$ if $i=0$ or $j=0$. There are coordinates $\Pi_i^\pm$, equal to $P_i^\pm$ plus linear combinations of the $a_v$ or of the $b_v$, such that
\begin{equation}\label{eq:square}
2K=\sum_{i,j\ge1}D_{ij}\dot\Pi_i^+\dot\Pi_j^-+\sum_{i\ge1}2K_i+\sum_vm_v\dot a_v\dot b_v-\sum_{v,u}m_vm_uE_{j(v)i(u)}\,\dot a_v\dot b_u ,
\end{equation}
where $i(v)\to v\to j(v)$.
\end{lemma}
\begin{proof}
Complete the square with $\Pi_i^+=P_i^++\sum_vm_vE_{j(v)i}a_v$ and $\Pi_j^-=P_j^-+\sum_vE_{ji(v)}m_vb_v$.
\end{proof}

\paragraph{The limit.} Let $\sigma\to0$ and
\[
\Pi_i^\pm=\frac1\sigma\,\hP_i^\pm ,
\]
while the parts $T_i$ keep finite positions $\rho^\pm$ and velocities. Put $\hP_0^\pm=0$. Then $x_v,y_v=O(\sigma)$, and by \eqref{eq:square} the equations of motion are holomorphic in $\sigma$ near $\sigma=0$. For $\sigma=0$ the $\hP_i^\pm$ are linear functions of the time $s$. The parts move independently of them, with the kinetic energy
\begin{equation}\label{eq:rest}
2K_\circ=\sum_i2K_i-\sum_{v,u}m_vm_uE_{j(v)i(u)}\,\dot\rho_{t(v)}^+\dot\rho_{t'(u)}^-+\sum_vm_v\dot\rho_{t(v)}^+\dot\rho_{t'(v)}^- .
\end{equation}
For $i\to v\to j$ let
\[
\hX_v=\hP_i^+-\hP_j^+=A_v(s-s_v),\qquad\hk_v=\hP_j^--\hP_i^-=B_v(s-s_v').
\]
By \eqref{eq:dyad}
\begin{equation}\label{eq:small}
y_v=\sigma\,\frac{l'^2}{\hX_v}+O(\sigma^2),\qquad x_v=\sigma\,\frac{l^2}{\hk_v}+O(\sigma^2).
\end{equation}
So the equations are singular at the times $s_v$ and $s_v'$. There the joint $v$ meets, in one of the two coordinates, the part from which it was infinitely far away. The return maps of small circles round these times are holomorphic in $\sigma$. For $\sigma=0$ they are the identity. The brackets of the $\hP_i^\pm$ with their velocities have the order $\sigma^2$, so the numbers $A_v,B_v,s_v,s_v'$ are constants in all brackets of first terms. By \eqref{eq:h} a term $\lambda\,\dot\rho\,\dot y_v$ of $2K$, with a constant $\lambda$ and a function $\rho$ of the positions in the $T_i$, contributes to the first term of the return map round $s_v$ the function
\begin{equation}\label{eq:kick}
\sigma\,h,\qquad h=-\frac{\lambda l'^2}2\oint\rho'\Bigl(\frac1{\hX_v}\Bigr)'\dd s=\frac{\lambda l'^2}2\oint\frac{\rho''}{\hX_v}\,\dd s=\pi i\,\frac{\lambda l'^2}{A_v}\,\rho''(s_v),
\end{equation}
and a term $\lambda\,\dot x_v\dot\rho$ contributes $\pi i\,\lambda l^2\rho''(s_v')/B_v$ round $s_v'$. All other terms with $x_v,y_v$ are products of two of them and have the order $\sigma^2$.

\paragraph{Orientations without cycles.} Suppose that the arrows $i\to j$ between $T_1,\dots,T_r$ contain no directed cycle. Then $D$ is triangular in a suitable order, $\det D=M_1\cdots M_r>0$, and $E_{ij}\ne0$ for $i\ne j$ only if a directed path leads from $i$ to $j$. Let all parts except $T_1$ and $T_0$ be single joints, and let
\[
T_1\to v\to T_i,\qquad T_j\to u\to T_1,\qquad(i,j\ne1).
\]
If $E_{ij}$ or $E_{i1}$ or $E_{1j}$ were not $0$, there would be a directed cycle through $T_1$. So $K_\circ=K_1$: the part $T_1$ moves like a thrown chain by itself. Its first couplings at the times $s_v$ and $s_u'$ are
\begin{equation}\label{eq:couplings}
m_v\,\dot\rho_{t(v)}^+\,\dot y_v\qquad\text{and}\qquad m_u\,\dot x_u\,\dot\rho_{t'(u)}^- .
\end{equation}

\section{Closed chains}\label{sec:chains}

\begin{proposition}\label{prop:one}
Let the parts except $T_0$ and $T_1$ be single joints, let the arrows between $T_1,\dots,T_r$ contain no directed cycle, and let $T_1$ be one bar with the arrows $T_1\to v\to T_i$ and $T_j\to u\to T_1$ at its two ends. There is no complete commuting set of meromorphic first integrals.
\end{proposition}
\begin{proof}
Let the bar $T_1$ have the length $l$, the masses $\mu_0,\mu_1$ at the ends $t(v),t'(u)$, and the angle $\theta$. Then
\begin{equation}\label{eq:onebar}
\rho_{t(v)}^+=-\frac{\mu_1l}{M_1}\,e^{i\theta},\qquad\rho_{t'(u)}^-=\frac{\mu_0l}{M_1}\,e^{-i\theta},\qquad K_1=\tfrac12I\dot\theta^2,\quad I=\frac{\mu_0\mu_1l^2}{M_1},
\end{equation}
where $M_1=\mu_0+\mu_1$. For $\sigma=0$ the bar turns freely, $\theta(s)=\theta+ws$. By \eqref{eq:couplings} and \eqref{eq:kick} the return maps round $s_v$ and $s_u'$ act on functions of $(\theta,w)$ first by $\sigma\br\cdot{c_0}$ and $\sigma\br\cdot{c_1}$ with
\[
c_0=\pi i\,\frac{m_v\mu_1l_v^2l}{M_1A_v}\,w^2e^{i(\theta+ws_v)},\qquad
c_1=-\pi i\,\frac{m_u\mu_0l_u^2l}{M_1B_u}\,w^2e^{-i(\theta+ws_u')},
\]
where $l_v$, $l_u$ are the lengths of the bars from $v$ to $T_i$ and from $u$ to $T_j$. The masses are positive, so no constant vanishes. By \eqref{eq:first} and Lemma \ref{lem:rod} no $C_j$ is the identity, and Proposition \ref{prop:maps} applies.
\end{proof}

\begin{proposition}\label{prop:two}
Let $K_\circ$ be the kinetic energy of a thrown chain of two bars with positive masses $\mu_0,\mu_1,\mu_2$ at its joints, and let $x_1,x_2$ be the differences of $p^+$ along the bars. Let the terms of $2K$ of the order $\sigma$ that are singular at a time $s_*$ be $\dot\Lambda\,(\sigma/\hX)^{\cdot}$ with $\hX=A(s-s_*)$ and $\Lambda=b_1x_1+b_2x_2$, $(b_1,b_2)\ne0$. There is no complete commuting set of meromorphic first integrals.
\end{proposition}
\begin{proof}
\emph{The two bars near infinity.} Let $l_1,l_2$ be the lengths, $y_i=l_i^2/x_i$ and $M=\mu_0+\mu_1+\mu_2$. The kinetic energy is
\[
2K_\circ=\frac1M\bigl(\mu_0(\mu_1+\mu_2)\,\dot x_1\dot y_1+\mu_0\mu_2\,(\dot x_1\dot y_2+\dot x_2\dot y_1)+\mu_2(\mu_0+\mu_1)\,\dot x_2\dot y_2\bigr).
\]
With $b=\mu_0\mu_2/M$ and
\[
X=x_1+\frac{\mu_0+\mu_1}{\mu_0}\,x_2,\qquad\kappa=y_2+\frac{\mu_1+\mu_2}{\mu_2}\,y_1
\]
this becomes
\begin{equation}\label{eq:twobars}
2K_\circ=b\,\dot X\dot\kappa-\mu_1\,\dot x_2\dot y_1 .
\end{equation}
Let $X=\hat x/\tau$, $\kappa=\hat k/\tau$ with $\tau\to0$. Then $x_2=\tau l_2^2/\hat k+\cdots$ and $y_1=\tau l_1^2/\hat x+\cdots$, and in the limit
\[
\hat x=P(s-s_1),\qquad\hat k=Q(s-s_2),\qquad\br{\hat k}P=\br{\hat x}Q=\frac2b .
\]
Put $y=\hat kP-\hat xQ=PQ(s_1-s_2)$. Then
\begin{equation}\label{eq:weights}
\br Py=-\tfrac2bP,\quad\br{\hat x}y=-\tfrac2b\hat x,\quad\br Qy=\tfrac2bQ,\quad\br{\hat k}y=\tfrac2b\hat k .
\end{equation}

\emph{Two maps.} Let $\sigma=\tau^N\tilde\sigma$ with large $N$. Then all return maps are holomorphic in $(\tilde\sigma,\tau)$. Let $C_0$ belong to a circle round $s_1$ and $C_1$ to a circle round $s_*$. For $\sigma=0$ the last term of \eqref{eq:twobars} gives the first term $\tau^4\br\cdot{c_0}$ of $C_0$ with
\begin{equation}\label{eq:c0}
c_0=\frac{\mu_1l_1^2l_2^2}2\oint\Bigl(\frac1{\hat k}\Bigr)'\Bigl(\frac1{\hat x}\Bigr)'\dd s=-2\pi i\,\mu_1l_1^2l_2^2\,\frac{Q^2}{P\,\hat k(s_1)^3}=-2\pi i\,\mu_1l_1^2l_2^2\,\frac{P^2Q^2}{y^3},
\end{equation}
because $\hat k(s_1)=y/P$. By \eqref{eq:kick} $C_1$ has in the order $\sigma$ the function
\[
\frac{\pi i}A\,\Lambda''(s_*),\qquad\Lambda=b_1X+b'x_2,\qquad b'=b_2-\frac{\mu_0+\mu_1}{\mu_0}\,b_1 .
\]
Here $x_2''=2\tau l_2^2Q^2\hat k^{-3}+\cdots$. The equation of motion for $\kappa$ is $bX''=-\mu_1l_2^2\kappa^{-2}\,(l_1^2/X)''+\cdots$, so $X''=-2\tau^3b^{-1}\mu_1l_1^2l_2^2\,P^2\hat k^{-2}\hat x^{-3}+\cdots$. Up to a constant factor and a power of $\tau$ the first term of $C_1$ is therefore
\[
c_1=Q^2\hat k^{-3}\ \text{ if }b'\ne0,\qquad c_1=P^2\hat k^{-2}\hat x^{-3}\ \text{ if }b'=0,
\]
at the time $s_*$. In both cases $\br{c_1}y=-\frac2bc_1$ by \eqref{eq:weights}, and $\br{P^2Q^2}y=0$.

\emph{Commutators.} The lowest power of $\tilde\sigma$ in $C_j-1$ is $\tilde\sigma^{F_j}$ with the Fibonacci number $F_j$. The first term in $\tau$ of its coefficient is the bracket with $c_j$, where $c_{j+1}=\br{c_j}{c_{j-1}}$. By Lemma \ref{lem:fib}(a) no $c_j$ is constant. So no $C_j$ is the identity, and Proposition \ref{prop:maps} applies.
\end{proof}

\begin{proof}[Proof of Theorem \ref{thm:chain}, except for five bars with one bar fixed]
For $n=3$ the chain is rigid. For $n=4$ the first integrals given after the theorem are independent. Let $n\ge5$.

\emph{One bar fixed, $n\ge6$.} Write $n=2r+3+k$ with $k\in\{1,2\}$ and $r\ge1$. Along the chain let the parts be $T_0,T_1,\dots,T_r$, where $T_1$ is a chain of $k$ bars and $T_2,\dots,T_r$ are single joints. They need $r+1$ connecting joints and $2+(k+1)+(r-1)+(r+1)=n$ joints altogether. Orient
\[
T_0\to T_r\to T_{r-1}\to\dots\to T_2\to T_1\to T_0 .
\]
Between $T_1,\dots,T_r$ there is no directed cycle. For $k=1$ use Proposition \ref{prop:one}. For $k=2$ the coupling at $s_v$ is $m_v\dot\rho_{t(v)}^+\dot y_v$ with
\begin{equation}\label{eq:rhozero}
\rho_{t(v)}^+=-\frac{(\mu_1+\mu_2)x_1+\mu_2x_2}M\ne0,
\end{equation}
and Proposition \ref{prop:two} applies.

\emph{One joint fixed.} Use the same construction with $T_0$ a single fixed joint. Now $n=2r+2+k$, so $n\ge5$ suffices. For $r=1$ the arrows go from the fixed joint through one connector to $T_1$ and back through the other. In particular the two leading kicks use different coordinates of the moving centre and their times are distinct for generic velocities. The two couplings in \eqref{eq:couplings} and the linear form in \eqref{eq:rhozero} are unchanged.
\emph{Thrown, $n\ge7$.} Write $n=2r+k$ with $k\in\{1,2\}$ and $r\ge3$. Along the closed chain let the parts be $T_1,\dots,T_r$ as before, with $r$ connecting joints. Orient
\[
T_r\to T_1\to T_2,\qquad T_r\to T_{r-1}\to\dots\to T_2 .
\]
There is no directed cycle, and the same two propositions apply.

\emph{Thrown, $n=6$.} Take $r=2$, let $T_1$ be a chain of two bars and $T_2$ a single joint, and orient both connecting joints $v,u$ from $T_1$ to $T_2$. By \eqref{eq:square} with $E_{21}=0$, $K_\circ=K_1$. Now $\hX_v=\hX_u$, so $y_v$ and $y_u$ are singular at the same time. If $l_v,l_u$ are the lengths of the bars from $v$ and $u$ to $T_2$, the coupling is $\dot\Lambda(\sigma/\hX_v)^\cdot$ with
\[
\Lambda=m_vl_v^2\,\rho_{t(v)}^++m_ul_u^2\,\rho_{t(u)}^+,\qquad\rho_{t(u)}^+=\frac{\mu_0x_1+(\mu_0+\mu_1)x_2}M .
\]
By \eqref{eq:rhozero} $\Lambda=0$ would imply $\mu_0/(\mu_1+\mu_2)=(\mu_0+\mu_1)/\mu_2$, that is $\mu_0\mu_2=(\mu_0+\mu_1)(\mu_1+\mu_2)$. This is impossible for positive masses. So Proposition \ref{prop:two} applies.

\emph{Thrown, $n=5$.} Take $r=2$, let $T_1$ be a bar and $T_2$ a single joint of mass $m$, and orient $T_1\to v\to T_2\to u\to T_1$. This is a directed cycle, and
\[
D=\begin{pmatrix}M_1&m_v\\m_u&m\end{pmatrix},\qquad\Delta=\det D=M_1m-m_vm_u .
\]
Suppose $\Delta\ne0$. With the notation \eqref{eq:onebar}, \eqref{eq:square} becomes
\[
\begin{aligned}
2K&=\sum_{i,j}D_{ij}\dot\Pi_i^+\dot\Pi_j^-+\frac{\mu_0\mu_1m\,l^2}\Delta\,\dot\theta^2\\
&\quad+\frac{M_1m_v}\Delta\,\dot\rho_{t(v)}^+\,(m\dot y_v-m_u\dot y_u)+\frac{M_1m_u}\Delta\,(m\dot x_u-m_v\dot x_v)\,\dot\rho_{t'(u)}^-+O(\sigma^2).
\end{aligned}
\]
Here $\hX_u=-\hX_v$ and $\hk_u=-\hk_v$. If $l_v,l_u$ are the lengths of the bars from $v$ and $u$ to $T_2$ and $l_v',l_u'$ those of their bars to $T_1$, then by \eqref{eq:small}
\[
m\,y_v-m_u\,y_u=\sigma\,\frac{m\,l_v^2+m_u\,l_u'^2}{\hX_v}+\cdots,\qquad m\,x_u-m_v\,x_v=\sigma\,\frac{m\,l_u^2+m_v\,l_v'^2}{\hk_u}+\cdots .
\]
All constants are different from $0$. So the return maps round the zeros of $\hX_v$ and of $\hk_u$ have first terms as in Lemma \ref{lem:rod}, and there is no complete commuting set.

It remains to choose the bar $T_1$ such that $\Delta\ne0$. Number the joints cyclically $0,\dots,4$ and let $m_0$ be the largest mass. If $\Delta=0$ for the bar $\{0,1\}$ and for the bar $\{4,0\}$, then
\[
(m_0+m_1)m_3=m_4m_2,\qquad(m_4+m_0)m_2=m_3m_1 .
\]
The first equation gives $m_0m_3<m_4m_2\le m_0m_2$, the second $m_0m_2<m_3m_1\le m_3m_0$. This is a contradiction.
\end{proof}

\section{The five-bar linkage with a fixed bar}\label{sec:five}

Four rods connect the fixed joints $q_1$ at $p^\pm=0$ and $q_2$ at $p^\pm=-l_0$. Let $l_1,l_2,l_3,l_4$ be their lengths from $q_1$ to $q_2$, and let the moving joints be $v,t,u$ with the masses $m_v,\mu,m_u$. The chosen orientation of Section \ref{sec:apart} is
\[
t\to v\to q_1,\qquad q_2\to u\to t .
\]
The part $T_1$ is now the single joint $t$, and nothing finite is left. The return maps come from the two joints $v$ and $u$ alone.

\paragraph{Coordinates.} Let $\xi=p_v^+$ and $\eta=p_t^-+\frac{m_v}\mu\,\frac{l_1^2}\xi$. By \eqref{eq:dyad}
\begin{equation}\label{eq:five}
\begin{gathered}
2K=\mu\,\dot\xi\dot\eta-\mu\,\dot x_v\dot p_t^-+m_u\,\dot x_u\dot p_u^-,\\
x_v=\frac{-l_2^2}{p_t^--l_1^2/\xi},\qquad x_u=\frac{l_4^2}{p_u^-+l_0},\qquad p_u^-=p_t^--\frac{l_3^2}{\xi+l_0-x_v-x_u} .
\end{gathered}
\end{equation}
If $\xi$ and $\eta$ are of the order $1/\sigma$, the motion is uniform up to small terms:
\[
\xi=\frac1\sigma P(s-s_1),\qquad\eta=\frac1\sigma Q(s-s_2),\qquad\br{\hat\eta}P=\br{\hat\xi}Q=\frac2\mu,\qquad(\hat\xi,\hat\eta)=\sigma(\xi,\eta).
\]
Put $y=\hat\eta P-\hat\xi Q=PQ(s_1-s_2)$. Near $s_1$, at a distance of the order $\sigma$, the bar $q_1v$ is singular at $\xi=0$ and the bar $tu$ is singular at $\xi=-l_0$. We go round the first of these two times and not round the second.

\begin{lemma}\label{lem:fine}
Let $C_0$ be the return map of the curve that leads from $s=0$ to the neighbourhood of $s_1$, goes once round $\xi=0$ but not round $\xi=-l_0$, and leads back. Uniformly for the initial states in a polydisc and for $\sigma\to0$ in a sector,
\begin{equation}\label{eq:fine}
C_0=1+\sigma^3\br\cdot{c_0}+O(\sigma^4),\qquad c_0=-4\pi i\,G\,\frac{P^3}{y^2},\qquad G=\frac{m_vm_u}{\mu\,l_0^3}\,l_1^2l_3^2l_4^2 .
\end{equation}
\end{lemma}
\begin{proof}
\emph{The perturbation.} For large $\eta$ and for $\xi$ at a positive distance from $0$ and $-l_0$ let $\Lambda$ be the sum of the last two terms of $2K$. Let $\dot\xi=P/\sigma$ and $\dot\eta=Q/\sigma$. Then
\[
\dot p_t^-=\frac1\sigma\Bigl(Q+\frac{m_vl_1^2}\mu\,\frac P{\xi^2}\Bigr),\qquad
\dot p_u^-=\dot p_t^-+\frac1\sigma\,\frac{l_3^2P}{(\xi+l_0)^2}+O(1),
\]
and because of $x_v=-l_2^2/\eta+\cdots$, $x_u=l_4^2/\eta+\cdots$
\begin{equation}\label{eq:lambda}
\Lambda=-\frac{\sigma^2}{\hat\eta^2}\Bigl(\mu l_2^2\,\dot p_t^-\bigl(\dot p_t^-+\tfrac1\sigma\,l_1^2P\xi^{-2}\bigr)+m_ul_4^2\,(\dot p_u^-)^2\Bigr)(1+O(\sigma)).
\end{equation}

Here $1+O(\sigma)$ is understood term by term in each summand. Thus $\Lambda$ is bounded and holomorphic, also near $\xi=\infty$ in the variable $1/\xi$ when $\hat\eta$ stays away from zero. The implicit equation for $p_u^-$ has derivative tending to one after moving its right side to the left.
The Lagrangian multiplied by $\sigma^2$ is $\mu\hat\xi'\hat\eta'/2+\sigma^2\Lambda/2$. Write $x=\hat\xi$, $Y=\hat\eta$, and from now on use $\mu Q/2,\mu P/2$ for their conjugate momenta. Thus $P,Q$ differ from the velocities by $O(\sigma^2)$ and the Hamiltonian is $H=\mu PQ/2-\sigma^2\Lambda/2+O(\sigma^4)$.

\emph{A common domain.} A contour of radius $O(\sigma)$ in time need not separate the two singularities for all the initial points of a fixed polydisc. Use $x$ as the independent variable, on $P\ne0$. At a given energy $H$ solve for $Q$. In the extended phase space the form $\mu(Q\,\dd x+P\,\dd Y)/2-H\,\dd s$ gives canonical pairs $(Y,\mu P/2),(s,-H)$ and Hamiltonian
\[
 -\mu Q/2=-H/P-\sigma^2\Lambda(x/\sigma,Y,P,2H/(\mu P))/(2P)+O(\sigma^4).
\]
Move from the initial $x$ to $\sigma\xi_*$ along a path of bounded length avoiding fixed small discs in $\xi$ about $0,-l_0$. Take the outer portion fixed up to short arcs at its ends, the middle radial, and the inner portion fixed in $\xi$. Use a narrow sector and choose the free values of $Y$ bounded away from zero. On this path all state derivatives of the perturbation are $O(\sigma^2)$ on a common neighbourhood. Hence transport differs from free transport by $O(\sigma^2)$ with derivatives on smaller sets. Transport between an $s$-section and an $x$-section is canonical since the exterior derivative of the displayed form annihilates the extended trajectories. This also follows by differentiating the action at the two endpoints.

\emph{The loop.} Go round zero on a fixed contour in $\xi$ based at $\xi_*$. In this clock the Hamiltonian acquires a factor $\sigma$. Free transport round the loop is the identity. Its change of state along the loop is $O(\sigma)$, so the return is generated, up to $O(\sigma^4)$, by
\[
 h=-\frac{\sigma^3}{2P}\oint_{\xi=0}\Lambda(\xi,Y,P,2H/(\mu P))\big|_{\sigma=0}\,\dd\xi .
\]
Transport back by the inverse section map, thus ending at $s=0$. This yields a closed time path for each initial state. Locally the path may be held fixed by homotopy inside the continuation charts, which proves preservation of first integrals and symplecticity. Pulling back $h$ requires just the free transport to $x=0$ to this order.
In \eqref{eq:lambda} the powers $\xi^{-2},\xi^{-4}$ have no residue. Only the product of the two singular terms of $\dot p_u^-$ has one:
\[
\Res_{\xi=0}\Lambda=-\frac{m_ul_4^2}{\hat\eta^2}\cdot2\cdot\frac{m_vl_1^2P}\mu\cdot l_3^2P\cdot\Res_{\xi=0}\frac1{\xi^2(\xi+l_0)^2}=\frac{4GP^2}{\hat\eta^2},
\]
since the last residue is $-2/l_0^3$. This gives $h=-4\pi i\,\sigma^3GP/\hat\eta^2$ at the time at which $\hat\xi=0$. There $\hat\eta=y/P$, and $y$ and $P$ are constant along the uniform motion. This is \eqref{eq:fine}.
\end{proof}

The reflection $p^\pm\mapsto-p^\mp-l_0$ exchanges $q_1,v,l_1,l_2$ with $q_2,u,l_4,l_3$. It maps $P,Q,y$ to $-Q,-P,-y$ up to small terms. So the return map $C_1$ of a curve near $s_2$ that goes round the singularity of the bar $q_2u$ and not round that of the bar $vt$ has the first term $\sigma^3\br\cdot{c_1}$ with
\[
c_1=4\pi i\,G'\,\frac{Q^3}{y^2},\qquad G'=\frac{m_vm_u}{\mu\,l_0^3}\,l_1^2l_2^2l_4^2 .
\]

\begin{proof}[Proof of Theorem \ref{thm:chain} for five bars with one bar fixed]
As in \eqref{eq:weights}, $\br Py=-\frac2\mu P$ and $\br Qy=\frac2\mu Q$. So $\br{P^3}y=-\frac2\mu\cdot3P^3$ and $\br{Q^3}y=-\frac2\mu\cdot(-3)Q^3$. Since $G,G'>0$, Lemma \ref{lem:fib}(b) applies to $c_0,c_1$, and no $c_j$ is constant. By \eqref{eq:first} no $C_j$ is the identity. Proposition \ref{prop:maps} with a sector $\Omega$ shows that there is no complete commuting set, for all lengths and all positive masses.
\end{proof}

\section{Two loops with a common bar}\label{sec:loops}

Let the joints be $A,B,C,D,E,F$ and the bars
\[
AB;\qquad BC,\ CD,\ DA;\qquad BE,\ EF,\ FA .
\]
The masses are $m_A,\dots,m_F$ and the lengths $l_{AB},\dots$ If neither chain consists of two pairs of bars of equal lengths, the configuration space modulo translations is irreducible: by Lemma \ref{lem:irr} it is the product of $\C\setminus0$, for the rotations, with two irreducible curves, the shapes of the two chains.

\paragraph{A rod at infinity.} Let $C$ go to infinity in $p^+$ and let $A$ and $B$ go apart in $p^-$. More precisely, let
\begin{equation}\label{eq:loopend}
\begin{aligned}
p_B^+&=p_A^++\ve_1,& p_F^+&=p_A^++x,& p_E^+&=p_F^++\ve_2,& p_D^+&=p_A^++\ve_3,\\
p_F^-&=p_A^-+\frac{l_{FA}^2}x,& p_E^-&=p_B^-+\frac{l_{BE}^2}{x+\ve_2-\ve_1},& p_C^-&=p_B^-+\eta_1,& p_D^-&=p_C^-+\eta_2 .
\end{aligned}
\end{equation}
With $X=p_C^+-p_A^+$ and $\kappa=p_A^--p_B^-$ of the order $1/\sigma$ the equations of the other bars are
\begin{equation}\label{eq:loopsmall}
\begin{gathered}
\ve_1=-\frac{l_{AB}^2}\kappa,\qquad\ve_2=-\frac{l_{EF}^2}\kappa+\cdots,\qquad\ve_3=-\frac{l_{DA}^2}\kappa+\cdots,\\
\eta_1=\frac{l_{BC}^2}X+\cdots,\qquad\eta_2=-\frac{l_{CD}^2}X+\cdots .
\end{gathered}
\end{equation}
So $BE$ and $FA$ become parallel, and $x$ is the only finite coordinate. Let $M=m_A+m_F$. If \eqref{eq:loopend} is inserted into \eqref{eq:bar} and the square is completed, the result is
\begin{equation}\label{eq:loopK}
\begin{aligned}
2K&=\dot\Pi_1^+\dot\Pi_1^-+\dot\Pi_2^+\dot\Pi_2^-+\dot x\,\dot R+m_El_{BE}^2\,\dot\ve_2\Bigl(\frac1x\Bigr)^{\!\cdot}+O(\sigma^2),\\
M\,R&=m_A\Bigl(m_F\frac{l_{FA}^2}x+m_E\frac{l_{BE}^2}{x+\ve_2-\ve_1}\Bigr)-m_Fm_D(\eta_1+\eta_2)-(m_Am_E-m_Bm_F-m_Dm_F)\,\eta_1 .
\end{aligned}
\end{equation}
Here $\Pi_1^-=Mp_A^-+(m_B+m_D+m_E)p_B^-+\cdots$ and $\Pi_2^-=m_Cp_B^-+\cdots$ are independent, and $\Pi_1^+=p_A^++\cdots$, $\Pi_2^+=p_C^++\cdots$, where the dots are bounded terms. For $\sigma\to0$ the $\sigma\Pi_i^\pm$ are linear in the time, and $x=l_{FA}e^{i\theta}$ is a rod that turns freely with the moment of inertia
\[
I=\frac{m_A}M\bigl(m_Fl_{FA}^2+m_El_{BE}^2\bigr)>0 .
\]

\paragraph{Its couplings.} Let $\sigma X\to A(s-s_X)$ and $\sigma\kappa\to B(s-s_\kappa)$. In the order $\sigma$ the terms of \eqref{eq:loopK} with $\eta_1,\eta_2$ are
\begin{equation}\label{eq:beta}
\beta\,\dot x\Bigl(\frac1X\Bigr)^{\!\cdot},\qquad\beta=\frac1M\bigl(m_Fm_D\,l_{CD}^2-(m_Am_E-m_Bm_F)\,l_{BC}^2\bigr),
\end{equation}
and by \eqref{eq:kick} they give the first term $\pi i\,\beta\,x''(s_X)/A$. The terms with $\ve_1,\ve_2$ are
\[
\frac{m_Am_E}Ml_{BE}^2\,\dot x\Bigl(\frac{\ve_1-\ve_2}{x^2}\Bigr)^{\!\cdot}+m_El_{BE}^2\,\dot\ve_2\Bigl(\frac1x\Bigr)^{\!\cdot} .
\]
For $x=l_{FA}e^{i(\theta+ws)}$ the functions $x''/x^2$ and $(1/x)''$ are both equal to $-w^2/x$. Hence for a function $f$ with a simple pole at $s_\kappa$
\[
\oint x'\Bigl(\frac f{x^2}\Bigr)'\dd s=\oint f'\Bigl(\frac1x\Bigr)'\dd s=w^2\oint\frac fx\,\dd s ,
\]
and by \eqref{eq:h} and \eqref{eq:loopsmall} the first term at the time $s_\kappa$ is
\begin{equation}\label{eq:alpha}
\pi i\,\alpha\,\frac{w^2}{B\,x(s_\kappa)},\qquad
\alpha=\frac{m_El_{BE}^2}M\bigl(m_A(l_{AB}^2-l_{EF}^2)+Ml_{EF}^2\bigr)=\frac{m_El_{BE}^2}M\bigl(m_Al_{AB}^2+m_Fl_{EF}^2\bigr)>0 .
\end{equation}

\begin{proof}[Proof of Theorem \ref{thm:loops}]
Number the edges of each path from $A$ to $B$ by $1,2,3$. As $p_B^+-p_A^+$ tends to zero, each path has a choice of the edge $j$ carrying the large minus difference, while the other two plus differences are opposite to leading order. In projective shape, divide by one of these latter differences. The resulting three boundary points have precisely coordinates $AB,j$ zero. At each, the cubic is smooth since the two linear coefficients there are nonzero. The line pairing $AB$ with $j$ passes through that point and neither of the other two. Thus an irreducible cubic offers all choices, a line offers its own choice, and a residual conic offers both remaining choices. This lists the components by Lemma~\ref{lem:irr}, since two distinct lines force a third and a repeated line would give a singularity at its boundary point. The product description holds componentwise.

The calculation above uses choice $1$ on $ADCB$ and $2$ on $AFEB$. Reversing $A,B$ uses $3$ and $2$. If one loop offers both $1,3$ and the other offers $2$, label them in this order.
If $\beta\ne0$, the first terms at $s_X$ and $s_\kappa$ are as in Lemma \ref{lem:rod}, and Proposition \ref{prop:maps} applies.

Let $\beta=0$. The exchange $A\leftrightarrow B$, $C\leftrightarrow D$, $E\leftrightarrow F$ is a reversal of the labelling. It gives a second place at infinity with $\alpha^*>0$ and
\[
\beta^*=\frac1{m_B+m_E}\bigl(m_Em_C\,l_{CD}^2-(m_Bm_F-m_Am_E)\,l_{DA}^2\bigr).
\]
From $\beta=0$ follows $m_Am_E-m_Bm_F>0$, and therefore $\beta^*>0$. So the proof works there.

Suppose first that one cubic is irreducible. The only remaining case with this hypothesis is a line of type $1$ or $3$ in the other loop. Reverse ends if needed to make this type $1$. Keep choice $1$ on $ADCB$. Now $F=B$, $E=B+x$ in vector notation, with $x$ of constant length $l_{BE}$, and we use $x$ also for its plus coordinate. Merge the mass at $F$ with $B$. In the kinetic form the plus variables $p_A^+,p_C^+$ multiply respectively the minus sums over the other joints and over $C$, with their masses. Complete these two products as in \eqref{eq:square}. Explicitly, writing $b=p_B^+-p_A^+=-l_{AB}^2/\kappa$, the residual terms for $B,D,E$ pair their plus offsets from $A$ with their minus offsets from $C$. Indeed the plus offsets on these three joints pair with the large minus coordinate of $C$, and the contribution is absorbed by translation of $p_C^+$. Their minus offsets are $-\eta_1,\eta_2,l_{BE}^2/x-\eta_1$, respectively. The residual form is therefore
\[
 m_E\dot x(l_{BE}^2/x)^{\cdot}
 -m_E\dot x\dot\eta_1+m_E\dot b(l_{BE}^2/x)^{\cdot}+O(\sigma^2).
\]
The two large products are independent since $m_A$ and $m_C$ are positive. The last two displayed couplings give nonzero opposite weights at the two times by \eqref{eq:kick}. Lemma~\ref{lem:rod} finishes the proof.

It remains to treat a conic paired with another conic or with a line. Each conic offers at least one endpoint choice, $1$ or $3$. If the other factor has an endpoint choice too, make it the first path, reversing both paths to give it choice $1$. Put the conic second. If the other factor is a line of type $2$, put the conic first with choice $1$. We give the details because either of the first residues can vanish.

\paragraph{Square completion for the remaining cases.}
Write
\[
 L=l_{AB}^2,\quad P=l_{AD}^2,\quad H=l_{DC}^2,\quad J=l_{CB}^2,
 \qquad f=l_{AF}^2,\quad g=l_{FE}^2,\quad h=l_{EB}^2.
\]
Take $X,\kappa$ as above and set
\[
 b=-L/\kappa,\quad a=p_D^+-p_A^+,\quad
 \eta_1=J/(X-b),\qquad\eta_2=-H/(X-a).
\]
Thus $a=P/(-\kappa+\eta_1+\eta_2)$. Use $A^+,C^+$ as the two large plus coordinates, writing $A^\pm=p_A^\pm$ and similarly elsewhere. For $i\ne C$ write $u_i=p_i^+-A^+$. Use $A^-,C^-$ as minus coordinates, writing $v_i$ for the offset from one or the other. The group based at $A^-$ includes $A$ and the vertices of the second path strictly before its selected edge. The group based at $C^-$ contains the rest. In particular
\[
 (u_B,v_B)=(b,-\eta_1),\qquad (u_D,v_D)=(a,\eta_2).
\]
Let $M$ be the mass of the first group, $N$ that of the second excluding $C$, and put
\[
 d_A=M^{-1}\sum_{\rm first}m_i u_i,\quad
 d_C=m_C^{-1}\Big(\sum_{\rm second,\ i\ne C}m_i u_i-Nd_A\Big),
 \qquad V=\sum_{i\ne C}m_i v_i.
\]
Completing the products in $2K$ gives the two free products with coordinate pairs
\[
 (A^++d_A,\,MA^-+NC^-+V),\qquad
 (C^++d_C,\,m_C C^-)
\]
and the residual form
\begin{equation}\label{eq:res}
 \sum_{i\ne C}m_i\dot u_i\dot v_i-\dot d_A\dot V .
\end{equation}
In particular
\[
 \bar X=X+d_C-d_A,\qquad \bar\kappa=\kappa-\eta_1+V/M
\]
are linear in the free coordinates. Scale these coordinates by $1/\sigma$, keeping the finite variable $x$ below. Write $U=\sigma\bar X$, $W=\sigma\bar\kappa$ and $r=1/\kappa$. All implicit equations below are regular on fixed contours away from $UW x=0$: after scaling the large variables the equations for their corrections have identity linear part at zero. The poles of $1/U,1/W$ on the limiting straight motion are distinct. We use dots or primes for time derivatives on these contours.

\paragraph{Second path of type $3$.}
Take $x=F^+-A^+$ and $e=E^+-A^+$. Then
\[
 (u_F,v_F)=(x,f/x),\quad
 (u_E,v_E)=(e,f/x-g/(x-e)),\qquad e=(h-L)r+O(\sigma^2).
\]
Indeed $e=b+h/(\kappa+v_E)$. The inertia in \eqref{eq:res} is $m_F(m_A f+m_E g)/M$. At the zero of $U$ the term of order one in $\sigma$ is
\[
 \frac{m_F}{M}(m_B J+m_D H)\,x'(1/X)'.
\]
At the zero of $W$, replacing $x'(e/x^2)'$ by $e'(1/x)'$ under the integral as above gives coefficient
$m_A m_E(f-g)/M$ on $e'(1/x)'$. Indeed the direct coefficient is $m_E[f-g-(m_F f+m_E(f-g))/M]$ and the replacement adds $m_Fm_E g/M$. Since this conic offers choice $3$, it has $h\ne L$ and $f\ne g$. Thus both returns are nonzero.

\paragraph{Second path of type $1$.}
Take $x=E^+-B^+$, $d=F^+-A^+$ and $y=F^--B^-$. Then
\[
 (u_E,v_E)=(b+x,h/x-\eta_1),\quad
 (u_F,v_F)=(d,y-\eta_1),\quad
 d=f/(-\kappa+y),\quad y=h/x-g/(x+b-d).
\]
Now $d_A=0$, the inertia is $m_E h$ and $-m_E x'\eta_1'$ gives a nonzero first return at the zero of $U$. Put $\delta=h-g$, $z=1/x$. At the zero of $W$ the first coupling is
$-(m_E L h+m_F f\delta)r'z'$. If it vanishes use
\[
 d=-fr-f\delta r^2z+O(\sigma^3),\qquad
 y=\delta z+g(f-L)rz^2+O(\sigma^2).
\]
The weight $-2$ part in order two of \eqref{eq:res} is
\[
 -m_F f\big[\delta^2(r^2z)'z'+g(f-L)r'(rz^2)'\big].
\]
These are all the terms of that weight. The entire first coupling canceled before replacing $r$ by $\sigma/W+O(\sigma^2)$. The order zero shift $\bar X-X$ is a multiple of $x$ modulo $O(\sigma)$, so the expansion of $\eta_1$ through order two has no pole at $W=0$. Products of two small offsets at this order are independent of the rod. The first-order perturbation regular through $W=0$ can be included in the unperturbed flow when computing the residue.

Write $x'=i w x$ on the free rotation. Integration by parts gives the residues of $(r^2 z)'z'$ and $r'(r z^2)'$, with $r=\sigma/W$, as $2$ and $8/3$ times the common factor $\sigma^2(iw)^3 z(s_W)^2/W'(s_W)^2$, where $W(s_W)=0$. Thus we need
$\delta^2+4g(f-L)/3\ne0$. The canceled coupling requires $\delta<0$. If $f=g$ and $h=L$, then $f>L$ and the sum is positive. If $f=h$ and $g=L$, the sum is $(f-L)(f+L/3)\ne0$. These exhaust the conics offering choice $1$.

\paragraph{A parallelogram on the second path.}
Now the first path is the conic with choice $1$, so $P\ne L$. The second path is a line of type $2$, with $f=h$ and
\[
 (u_F,v_F)=(x,f/x),\qquad (u_E,v_E)=(x+b,f/x-\eta_1).
\]
The return at $W=0$ has nonzero weight $-1$ term by \eqref{eq:alpha}. Suppose $\beta=0$ in \eqref{eq:beta}. Put $c=m_F m_D/M$. By \eqref{eq:res}, besides the free rotor the remaining terms are
\[
 m_E f b'(1/x)'-c x'(\eta_2+(H/J)\eta_1)'
 -(m_B+m_E)b'\eta_1'+m_D a'\eta_2'.
\]
Here $\eta_2+(H/J)\eta_1=H(b-a)/((X-b)(X-a))$. At $U=0$ the middle coupling thus contributes in order three
\[
 -cH(P-L)\sigma^3 x'\big(1/(WU^2)\big)'.
\]
Its residue has degree three in $w$ after the factor $x(s_U)$ is removed, with nonzero leading coefficient: integrate by parts onto $x''$ and take the double pole at $U(s_U)=0$.

We check that no other term cancels it. In the last two products the order two term is independent of the rod. In order three a term of weight $+1$ comes only from the shift of $X$ by a constant multiple of $x$, hence is a multiple of $(1/W)'(x/U^2)'$ after removing $\sigma^3$. Its residue has degree at most one by integration by parts. Indeed $a=-Pr+O(\sigma^3)$ and the leading shift of $\kappa$ is a multiple of $1/x$. In $b'(1/x)'$ the first dependence of $b$ on $U$ is in order three via the order one terms of $\eta_1,\eta_2$ in $\bar\kappa$, independent of $x$. This gives weight $-1$. In free canonical coordinates the particle bracket costs two powers of $\sigma$. The order two polar perturbation independent of the rod therefore moves the particle only in order four and cannot change the order three rod return. Equivalently in passing to the Hamiltonian, contraction of this perturbation with earlier terms uses the particle inverse metric of order two. The earlier regular rod terms can again be incorporated in the flow through the disc. This proves the claimed nonzero extreme weight.

In these calculations use Lemma~\ref{lem:rod} with the indicated extreme weights. It works for any two nonzero integer weights and nonzero polynomial factors in $w$: the determinant term has strictly highest degree in $w$ at each step. If several weights occur in one return, taking the same extreme in every occurrence gives the unique extreme total weight by additivity. The nonconstant brackets prove the exclusion by Proposition~\ref{prop:maps}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:lines}]
Write the position of a random joint sampled proportionally to mass as $Iu+Jv+Kw$ relative to $A$. Here $u$ is the common bar from $A$ to $B$, and $v,w$ are the two extra vectors. The binary indicators $J,K$ have disjoint nonempty supports, so they have negative covariance. The coefficient matrix in the angular kinetic energy is the covariance of $(I,J,K)$ multiplied by the total mass and scaled by the three lengths in both indices. It is positive definite by testing first at $A,B$ and then on the two supports. Thus the common bar decouples precisely when the conditional mean of $I$ is the same on each support and on their complement. The complement includes $A,B$, so neither support can consist of one vertex. Both loops must then be parallelograms, and the condition is the stated mass test. In that case the independent bar and the pair have the required integrals.

Here is the obstruction for any connected real positive definite three by three coefficient matrix $A$. Write $z_i=e^{i\theta_i}$, so $2K=\dot z^t A (1/z)^{\cdot}$ with entrywise reciprocal. Choose three distinct indices $h,m,i$ with $a=A_{hm}\ne0$ and $c=A_{ii}-A_{ih}A_{im}/a\ne0$. Such a choice exists since otherwise, using any two edges sharing a vertex, the two equalities would force a zero principal minor or a missing edge. Put
\[
 X=z_h+(A_{im}z_i+A_{mm}z_m)/a,\qquad
 \kappa=1/z_m+(A_{hi}/z_i+A_{hh}/z_h)/a .
\]
The residual matrix after completing $a\dot X\dot\kappa$ is
$S=A_{(i,m),(i,h)}-A_{(i,m),m}A_{h,(i,h)}/a
=\sm c\beta\alpha\delta$.
Its determinant is nonzero. At least one of $\alpha,\beta$ is nonzero by connectivity and $A_{hh}A_{mm}>a^2$. Exchange the two null coordinates if necessary so $\beta\ne0$. Scale $X,\kappa$ by $1/\sigma$ as in \eqref{eq:twobars}. The residual rod has inertia $c$ and the first coupling at $\hat x=0$ is $\sigma\beta\dot z_i(1/\hat x)^{\cdot}$. If $\alpha\ne0$ the other pole has the opposite weight and the same order, proving the assertion.

If $\alpha=0$, then $A_{hi}\ne0$ and $\delta\ne0$. At $\hat k=0$ use
\[
 z_m=\sigma/\hat k+\sigma^2 A_{hi}/(a z_i\hat k^2)+O(\sigma^3).
\]
In $2K$ the first pole there is of order $\sigma^2$ and independent of the rod. It moves the scaled particle only in order four. In order three the only singular term of negative rod weight is
\[
 \sigma^3\delta(A_{hi}/a)(1/(z_i\hat k^2))'(1/\hat x)' .
\]
Indeed $1/z_h$ first involves $1/\hat k$ at order three with rod-independent coefficient. The earlier pole feeds back into the rod only in order five, and the regular terms of order one and higher do not change this leading residue. Integration by parts gives a nonzero multiple of $((1/\hat x)''/z_i)'$ at the second time. This has the exponential of weight minus one times a nonzero polynomial in angular velocity. Follow the lowest weight in every bracket. Lemma~\ref{lem:rod} still applies with this polynomial in place of $w^2$, since the determinant term gives the unique highest degree in $w$ in the bracket. This proves the exclusion, also with the forces of Section~\ref{sec:maps}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{m:cl}]
Apply the isotropic level and time scaling arguments of Section~\ref{sec:maps}. For the two-bar limit use first the inner scale on the contours of \eqref{eq:twobars}, then an outer scale of sufficiently high order. The inversions in the square completion are regular there and the rescaled two-bar motion tends to a uniform motion. The only noncompact contour in the scaled coordinates occurs in Lemma~\ref{lem:fine}. We give the details for rational poles there.

On the middle segment, with $x$ small and $w=\sigma/x$ small, after extracting monomials in $x,w$, the polar denominators are convergent series $\sum a_{ij}(Y)x^iw^j$ by \eqref{eq:five}. The same holds for coefficients of the two-form after the coordinate change. For each nonzero denominator there are finitely many coordinatewise minimal exponent pairs. Choose generic $Y$ at $x=0$ avoiding zeros of their coefficients. A monomial of largest modulus dominates away from finitely many annuli $|x|\asymp|\sigma|^\alpha$ where $0<\alpha<1$ is a tie of $i\alpha+j(1-\alpha)$. In each annulus the leading sum, divided by one of its monomials, is a nonzero Laurent polynomial in $x/\sigma^\alpha$. Choose a ray avoiding the arguments of its finitely many roots for all the ties. These bounds persist on small sectors and small fixed state neighbourhoods. Indeed terms above the minimal pairs are bounded in sum by $O(|x|+|w|)$ times the largest monomial by absolute convergence. The remaining compact arcs are chosen avoiding the zeros of the first coefficients as in Section~\ref{sec:maps}. Thus inverses and their derivatives cost at most fixed powers of $|\sigma|^{-1}$. In the magnetic case one may use the equations with the twisted form directly, dividing by the $x$ velocity, which stays away from zero. The change of vector field in this clock is uniformly small after time scaling, and bounded path length gives uniform convergence of the section maps. For holomorphic data fix the scale first as above. This proves the assertion.
\end{proof}
\section{Three or more loops}\label{sec:more}
The three choices at the boundary of each shape curve were
described in the proof of Theorem~\ref{thm:loops}. We call
choice $1$ or $3$ an endpoint choice. Its meaning depends on
the labelling of the two common ends. The following result requires
one labelling for all paths.

\begin{theorem}\label{thm:more}
Let $k\ge3$ thrown four-bar loops share the single bar $AB$,
with the other joints distinct as vertices. On any component
on which all $k$ paths admit the same endpoint choice, there
is no complete meromorphic family, even with the forces in
Theorem~\ref{m:cl}. This includes every list of irreducible
shape cubics. All masses and lengths are positive.
\end{theorem}

\begin{proof}
Reverse $A,B$ if necessary so every path offers choice $1$.
Take the first path $ADCB$ as in \eqref{eq:res}, with $C^+$
large. On the other paths $AF_jE_jB$ take the expansions for
type $1$ in that proof, with subscripts $j=2,\ldots,k$.
Thus $x_j=E_j^+-B^+$, $z_j=1/x_j$,
$\delta_j=h_j-g_j$, and $f_j,g_j,h_j$ denote the successive
squared lengths. Write $p_j=m_{E_j}$ and $q_j=m_{F_j}$.
These are independent charts since fixing $AB$ leaves a product
of the shape curves. Only $A$ is in the first minus group, so
$M=m_A$, $d_A=0$. The square completion gives exactly
\eqref{eq:res}, summed over all vertices. At order zero the
finite part consists of independent rotations of inertias
$p_jh_j$, with $x_j'=i w_jx_j$. The two free particle coordinates
$U,W$ and their derivatives are parameters in the leading
brackets. Write $s_U,s_W$ for their distinct zeros.

At $U=0$ the first couplings are $-p_j x_j'\eta_1'$.
The leading Hamiltonian is therefore a sum with all weights
$+e_j$ present, where $e_j$ is the $j$-th coordinate vector
of the rotation torus. At $W=0$ the first couplings are
$-A_j r'z_j'$ with
\[
 A_j=p_j L h_j+q_j f_j\delta_j,\qquad
 D_j=p_jh_j+q_j\delta_j,\qquad r=1/\kappa .
\]
If some $A_j\ne0$, the second return has a nonzero term of
weight $-e_j$. Otherwise the first couplings vanish identically
before expanding $r$. At order two the terms depending on the
rotors and singular at $W=0$ are
\[
 -\sum_j q_j f_j
 \left[\delta_j^2(r^2z_j)'z_j'+g_j(f_j-L)r'(rz_j^2)'\right],
 \qquad r=\sigma/W
\]
to this order. The calculation for type $1$ gives a nonzero
term of weight $-2e_j$ if
$\delta_j^2+4g_j(f_j-L)/3\ne0$ for some $j$.

\paragraph{When all these residues vanish.}
Here $\delta_j<0$, $f_j<L$ and
$D_j=p_jh_j(1-L/f_j)\ne0$. Keep the next term of $r$.
By the formula for $\bar\kappa$,
\[
 \kappa=W/\sigma-M^{-1}\sum_l D_lz_l+O(\sigma).
\]
On free rotations the following identity holds on the contour
for any such $r$:
\[
 \oint\left[(r^2z_j)'z_j'-\tfrac34 r'(rz_j^2)'\right]\dd s
 =\tfrac14\oint(rr''-2(r')^2)z_j^2\,\dd s
 =-\tfrac14\oint r^3\kappa''z_j^2\,\dd s .
\]
Indeed $(z_j^2)''=4z_jz_j''$, so two integrations by parts
give the first equality. For $j\ne l$ the resulting term in
order three of weight $-2e_j-e_l$ is a nonzero constant times
\[
 \frac{q_jf_j\delta_j^2D_l}{M}
 \oint\frac{z_j^2 z_l''}{W^3}\,\dd s .
\]
It does not vanish identically. The residue, after removing
$z_j(s_W)^2 z_l(s_W)$, is
$w_l^2(2w_j+w_l)^2/(2W'(s_W)^3)$. There are at least two
finite rotors.

Here are details ensuring that this mixed weight gives a term
of the return itself. Give $x_j$ weight $+e_j$, its reciprocal
weight $-e_j$, and the free particles weight zero. In the exact
residual form the terms from a finite path, with
$d_j=F_j^+-A^+$ and $y_j=F_j^--B^-$, are
\[
 p_j(b+x_j)'(h_jz_j-\eta_1)'
       +q_j d_j'(y_j-\eta_1)' .
\]
With $r$ held separate, $d_j$ is $r$ times a series in $rz_j$
and $y_j$ is $z_j$ times such a series, by the two implicit
equations for type $1$. Their direct cubic terms have weight
$-3e_j$ alone. The terms involving $\eta_1,\eta_2$ cannot have
total weight $-3$ at order three. Indeed $1/X$ starts in order
one, its first shift uses only the $x_j$, and the shifts
$b,a,d_j$ start in order one with weight zero. Thus the only
mixed weights of total degree $-3$ come from the displayed
correction to $r$ in the quadratic terms.

In passing to Hamiltonian coordinates a contraction through
a particle costs two further powers of $\sigma$. The order-two
polar terms independent of the rotors therefore move particles
only in order four. The order-one perturbation regular at $W=0$
has weight $+e_j$ in each summand. Its bracket or Legendre
cross term with an order-two polar perturbation cannot have
total weight $-3$. Equivalently include all terms regular in
the disc in the reference flow, with data prescribed at $s_W$.
Through order three one needs just the first variation in the
polar terms, as these start in order two. The order-two integral
vanishes identically on the rotors, so conjugating back to the
original section adds no term of weight $-3$. This proves the
claimed nonvanishing. In particular the terms of lowest total
weight are computed entirely on the free rotations.

\paragraph{Iteration.}
In each case choose a vertex $\alpha$ of the weights occurring
in the lowest total weight of the second leading Hamiltonian,
and an index $j$ with $\alpha_j\ne0$. Use $e_j$ from the first
Hamiltonian. Terms at the two times can be distinguished separately.
In coordinates based at $s_U$ their exponentials have the form
\[
 \exp\big(i(\lambda+\nu)\cdot\theta
              +i(s_W-s_U)\nu\cdot w\big)
\]
with $\lambda$ the weight accumulated at $s_U$ and $\nu$ the
weight accumulated at $s_W$. At lowest total weight the
coefficients are polynomials in $w$, by the residue calculations.
Distinct pairs give independent exponentials over these polynomials
for generic nonzero time difference, as is seen by restriction
to a generic line. The number of occurrences of each starting
Hamiltonian is fixed in each iterated bracket. Additivity and
the vertex property therefore isolate the terms using $e_j$
and $\alpha$ at every occurrence. The highest polynomial degree
in a bracket comes from differentiating both exponentials.
Its factor, up to sign, is
$(s_W-s_U)\alpha_j/(p_jh_j)$ times the determinant of the two
vectors of occurrence counts. This determinant is $\pm1$ by
the recursion of Lemma~\ref{lem:rod}. Thus the isolated term
survives at every step. Proposition~\ref{prop:maps} and the
force argument of Section~\ref{sec:maps} apply on these fixed
contours.
\end{proof}

\section{Parallelogram cells}\label{sec:cells}

\begin{proof}[Proof of Proposition \ref{prop:box}]
More generally let the joint $\nu=(\nu_1,\dots,\nu_k)$, $0\le\nu_a\le N_a$, have the mass $m_\nu=\mu_1(\nu_1)\cdots\mu_k(\nu_k)$. If all cells are parallelograms, the bars of one layer in one direction are parallel, so
\[
p_\nu^\pm=r_1^\pm(\nu_1)+\dots+r_k^\pm(\nu_k),
\]
where $r_a(0),\dots,r_a(N_a)$ are the joints of a chain of $N_a$ bars. Translate the chains so that $\sum_j\mu_a(j)\,r_a^\pm(j)=0$ for all $a$. Then the centre of mass of the box is at rest, and all mixed terms of $K$ vanish:
\[
2K=\sum_\nu m_\nu\,\dot p_\nu^+\dot p_\nu^-=\sum_{a=1}^k\frac{\prod_bM_b}{M_a}\sum_{j=0}^{N_a}\mu_a(j)\,\dot r_a^+(j)\,\dot r_a^-(j),\qquad M_a=\sum_j\mu_a(j).
\]
So the box moves like $k$ thrown chains of $N_1,\dots,N_k$ bars that do not influence one another. A thrown chain of one bar has the first integral $K$. A thrown chain of two bars has two degrees of freedom and the first integrals $K$ and angular momentum. Together they form a complete commuting set.
\end{proof}

A thrown window frame with $3\times3$ equal masses therefore has four commuting first integrals, the energy and the angular momentum of each of its two directions.

The proof still applies for pairwise independent coordinates under the normalized distribution of masses. Each mixed kinetic term only uses a two-coordinate marginal. One may thus replace the law by the product of its marginals without changing the kinetic energy or the centre.

For comparison, the component on which every loop cancels in pairs
is treated by the positive definite coupling criterion in
\cite{Open}. The indicators of the additional vectors have
disjoint nonempty supports, so for at least three loops their
covariance graph contains a clique of size at least three.
Theorem~\ref{thm:more} allows nonlinear shape curves and does
not use that criterion.

\section{A question}
\begin{question}
For three or more thrown four-bar loops sharing one bar, which
components without a common endpoint choice admit a complete
meromorphic family? In particular, what happens when nonlinear
shape curves occur together with parallelogram lines?
\end{question}
\enlargethispage{17pt}
\end{document}